\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Superlinear lower bounds for BCK and BoolBCK non-redundancy},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Combinatorics and constraint satisfaction}}
\newcommand{\Rela}{\mathsf{BCK}}
\newcommand{\Bool}{\mathsf{BoolBCK}}
\DeclareMathOperator{\NR}{NRD}
\newcommand{\e}{\mathbf e}
\newcommand{\F}{\mathbb F}
\newcommand{\word}[1]{\texttt{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{Superlinear lower bounds for BCK and\\BoolBCK non-redundancy}
\author{a1gaoshanlaiyige}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many constraints can a satisfiable instance contain if every
constraint has a witness violating that constraint alone? For the
five nonidentity permutations of three colors we construct instances
with at least $(1/3-o(1))n\log n/\log\log n$ constraints on $n$ variables.
This rules out the linear bound asked about by Brakensiek et al.
The nine-bit permutation-matrix predicate has the same lower bound
with constant $1/9$. The construction shares one variable per point
of a product of edge sets. Two six-cycle colorings ensure that a
single shared assignment supports all the required slices.
\end{abstract}

\section{The predicates and the bound}

An $R$-constraint applies a relation $R$ to an ordered tuple of variables.
A \emph{private witness} for a constraint is an assignment violating
it and satisfying all the others. An instance is \emph{non-redundant}
if every constraint has a private witness. Write $\NR(R,n)$ for the
largest size of such an instance on $n$ variables.

We use the convention of Brakensiek et al.~\cite{upper}, writing triples
as words. Thus
\[
 \Rela=\{021,102,120,201,210\}\subseteq\{0,1,2\}^3.
\]
Its Boolean counterpart $\Bool$ accepts exactly the nine-bit words
whose $3\times3$ row-major matrices are permutation matrices other than
the identity. These relations have been studied in connection with
chain length and CSP sparsification \cite{chain,shrink,upper}.

\begin{theorem}\label{th:main}
For natural logarithms and all sufficiently large $n$,
\begin{align*}
 \NR(\Rela,n)&\ge \left(\tfrac13-o(1)\right)
                  \frac{n\log n}{\log\log n},\\
 \NR(\Bool,n)&\ge \left(\tfrac19-o(1)\right)
                  \frac{n\log n}{\log\log n}.
\end{align*}
Both families are satisfiable. The three argument positions in the
first family use disjoint variable sets. Every triple in each chosen
private witness is a permutation, with $012$ at the exceptional clause.
\end{theorem}

Brakensiek et al.~\cite[Theorems 1.1--1.2]{upper} give upper bounds
$O(n^{4/3})$ and $O(n^{3/2}\log^{5/2}n)$, respectively. Their
Section~6 asks whether $\NR(\Rela,n)=O(n)$ is possible.
We rule out this possibility. The lower bounds leave the exact orders of growth open. In particular, the nine-bit relation here is
the full predicate, distinct from its projections studied in
\cite{shrink,upper}.

\clearpage\section{A product of edge sets}\label{sec:product}

Let $G=(A,B,E)$ be a finite simple bipartite graph with no four-cycle,
and let $m=|E|\ge1$. Fix $k\ge1$. For $\e=(e_1,\ldots,e_k)\in E^k$,
write $\e_{-j}$ for the tuple with $e_j$ deleted. Use one variable $C_{\e}$
at each point of $E^k$. Fixing a coordinate $j$ and a tuple $\mathbf f$
of the other edges defines a \emph{slice}. Allocate private variables
$A_{j,\mathbf f,a}$ and $B_{j,\mathbf f,b}$ for its copy of $A$ and $B$.

For each pair $(j,\e)$, write $e_j=ab$ with $a\in A$ and $b\in B$,
and impose the constraint
\begin{equation}\label{eq:clause}
 \Rela\bigl(A_{j,\e_{-j},a},B_{j,\e_{-j},b},C_{\e}\bigr).
\end{equation}
There are $k m^{k-1}$ slices. Assigning $0,2,1$ to the three
types of variables, respectively, satisfies every constraint.

\begin{lemma}\label{lem:product}
The instance \eqref{eq:clause} is non-redundant, with
\[
   N=m^k+k m^{k-1}(|A|+|B|)\quad\text{variables},\qquad
   T=k m^k\quad\text{constraints}.
\]
\end{lemma}

The counts follow from the construction. To see the difficulty in
finding a witness, prescribe the third colors $C_{\e}$ first.
Each slice now has an edge coloring, and we must supply vertex colors
that complete each edge to a permitted triple, apart from one specified
exception in one slice. The third color at a point belongs to all $k$
slices through that point. For $k=2$, one may picture the points as an $m\times m$ square.
Our task is to disturb one row at a single position while keeping
every column completable, even the column through that position.
The next two certificates achieve this in all dimensions.

\subsection{Isolating an edge}
Number the vertices of a six-cycle $0,\ldots,5$ in cyclic order.
Edge $t$ joins $t$ to $t+1$ modulo six. Even vertices belong to the
first part. The even endpoint always supplies the first argument.

\begin{lemma}\label{lem:fold}
For any edge $a_*b_*$ of $G$ and $d\in\{0,5\}$ there is a
bipartition-preserving graph map to the six-cycle under which the
inverse image of edge $d$ consists of $a_*b_*$ alone.
\end{lemma}
\begin{proof}
For $d=5$, map $a_*$ and $b_*$ to $0$ and $5$.
Map the other neighbors of $a_*$ to $1$ and the other neighbors
of $b_*$ to $4$. Send the remaining vertices of $A$ to $2$ and
those of $B$ to $3$. An edge mapping to $\{4,1\}$ would complete
a four-cycle through $a_*b_*$. All other images of edges are consecutive
on the cycle, and the only preimages of $0,5$ are $a_*,b_*$.
For $d=0$, compose with the reflection $x\mapsto -x\bmod 6$.
\end{proof}

\subsection{Two coloring certificates}\label{sec:tables}
A state $s$ is an integer from $0$ to $7$, viewed as three bits.
Write $\vee$ for bitwise OR. The first array lists the vertex colors
$P_t(s)$ and edge colors $Q_t(s)$ for the first cycle. Read each
eight-digit word from left to right in order of increasing $s$.
The second array lists a vertex completion for each of ten edge words
on the second cycle. Both six-digit words start at index zero.
\clearpage\noindent
\begin{minipage}[t]{.46\linewidth}\centering
\begin{tabular}[t]{@{}ccc@{}}
\toprule
$t$ & $P_t$ & $Q_t$\\ \midrule
0 & \word{00211222} & \word{11000000}\\
1 & \word{22122111} & \word{01010000}\\
2 & \word{10201222} & \word{21112111}\\
3 & \word{02020000} & \word{10101111}\\
4 & \word{21212222} & \word{00001111}\\
5 & \word{12120000} & \word{21002111}\\ \bottomrule
\end{tabular}

\medskip
\small The masks on the second cycle are
\[
 (r_0,\ldots,r_5)=(0,1,3,2,6,4).
\]
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\centering
\begin{tabular}[t]{@{}cc@{}}
\toprule
Edge word & Vertex word\\ \midrule
\word{000000}&\word{121212}\\
\word{000011}&\word{212120}\\
\word{011000}&\word{120212}\\
\word{100111}&\word{021202}\\
\word{110000}&\word{202121}\\
\word{110011}&\word{202120}\\
\word{111100}&\word{202021}\\
\word{111111}&\word{020202}\\
\word{210012}&\word{102120}\\
\word{211112}&\word{102020}\\ \bottomrule
\end{tabular}
\end{minipage}
\par\medskip

For vertex word $p$ and edge word $q$, form at position $u$ the word
\[
 \begin{cases}
    p_u\,p_{u+1}\,q_u,&u\text{ even},\\
    p_{u+1}\,p_u\,q_u,&u\text{ odd},
 \end{cases}
 \qquad\text{with subscripts modulo six.}
\]
Reading the first array down each column gives permitted words at all
positions except $u=5$, $s=0$, where the word is $012$.
For instance the column $s=0$ gives $p=\word{021021}$ and
$q=\word{102102}$. Every pair in the second array gives six permitted
words by the same test.

The remaining check is that for every $t$ and every background state
$b$, the edge word
\begin{equation}\label{eq:word}
       \bigl(Q_t(b\vee r_u)\bigr)_{u=0}^5
\end{equation}
appears in the second array. To make this check transparent, label
its rows $0,\ldots,9$ from top to bottom. The row numbers for
$b=0,\ldots,7$ are given below, one digit per state.
\begin{center}
\begin{tabular}{@{}ccl@{\qquad}ccl@{}}
\toprule
$t$ && Rows for $b=0,\ldots,7$ & $t$ && Rows for $b=0,\ldots,7$\\ \midrule
0 && \word{44000000} & 3 && \word{31317777}\\
1 && \word{26260000} & 4 && \word{11117777}\\
2 && \word{97779777} & 5 && \word{85119777}\\
\bottomrule
\end{tabular}
\end{center}
For example $t=5$, $b=0$ gives \word{210012}, so row $8$
supplies the vertex word \word{102120}.

\subsection{One exceptional clause}
\begin{proof}[Proof of Lemma~\ref{lem:product}]
Fix $(i,\e^*)$. Apply Lemma~\ref{lem:fold} once per coordinate,
distinguishing $e_j^*$ and taking $d=5$ for $j=i$ and $d=0$
otherwise. Write $u_j(e)$ for the image edge of $e$ in coordinate $j$.
Use this same map in every slice of that coordinate. Define
\begin{equation}\label{eq:shared}
 C_{\e}=Q_{u_i(e_i)}
        \left(\bigvee_{j\ne i}r_{u_j(e_j)}\right)
\end{equation}
with the empty OR equal to zero.

In an $i$-slice, the state in \eqref{eq:shared} is constant. Pull the
vertex colors of that column of the first table back along the $i$th
map. An exception occurs precisely when $u_i(e_i)=5$ and the state
is zero. Only mask $r_0$ vanishes, so the second condition holds
exactly when $e_j=e_j^*$ for all $j\ne i$. The unique exception is
therefore the prescribed constraint, with triple $012$.

In a $j$-slice with $j\ne i$, the quantities $t=u_i(e_i)$ and
$b=\bigvee_{\ell\notin\{i,j\}}r_{u_\ell(e_\ell)}$ are fixed. The edge
colors on that slice are the pullback of \eqref{eq:word}. Use the
corresponding vertex word of the second array. Every constraint in
this slice is satisfied, including the one through $\e^*$ when the
slice contains that point. All choices of vertex words use disjoint
private variables, so they give a single assignment.
\end{proof}

\clearpage\section{From a finite graph to every large budget}

For a power $q$ of two, let $G$ be the incidence graph of the points
of $\F_q^2$ and the lines $y=tx+c$ with $t,c\in\F_q$. Each side has
$q^2$ vertices of degree $q$. Two distinct points lie on at most one
common line, so the graph has no four-cycle. In Lemma~\ref{lem:product}
we obtain
\[
        N=q^{3k}(1+2k/q),\qquad T=kq^{3k}.
\]

\begin{proof}[Proof of Theorem~\ref{th:main}]
For a given large $n$, choose $q$ to be the smallest power of two at
least $\log n$ and set
\[
 k=\left\lfloor\frac{\log(n/(2\log n))}{3\log q}\right\rfloor .
\]
Then $\log n\le q<2\log n$, so $k\sim \log n/(3\log\log n)$
and $2k/q=o(1)$. In particular $k\ge1$ and
\[
 N\le\frac{n}{\log n},\qquad
 \frac{T}{N}=\frac{k}{1+2k/q}=(1-o(1))k
\]
for all sufficiently large $n$. Use $\lfloor n/N\rfloor$ disjoint
copies and leave the remaining variables unused. A private witness
in one copy extends by satisfying assignments on the others. The
number of constraints is at least $(n-N)T/N$, giving the first bound.

For the second bound, start with $\lfloor n/3\rfloor$ color variables.
Replace each by three bits, and each ordered clause by the matrix
whose rows are the three bit triples in argument order. Encode a color
by the unit vector in its column, numbered from zero. The private
witnesses give permutation matrices everywhere, with identity exactly
at the intended constraint. They therefore work without any extra
constraints enforcing unit vectors. The same encoding preserves the
satisfying assignment. The factor of three in the variable budget gives
the constant $1/9$.
\end{proof}

\begin{corollary}
The same bounds apply to the length of a chain of strict decreases
of solution sets. For the complementary predicates they apply to the
minimum support of a reweighted subinstance preserving the total
satisfied weight of every assignment within a multiplicative factor
$1\pm\varepsilon$, for $0\le\varepsilon<1$.
\end{corollary}
\begin{proof}
In any ordering, the private witness for the next clause is a solution
lost at that step. After complementing all clauses of the unweighted
instance, the same witness has value one and has value zero whenever
its own clause is removed, regardless of the other weights.
\end{proof}

\smallskip\par\noindent\small\textbf{Provenance and verification.}
This is a revised proof of the lower bound in \cite{notes}. The
construction, finite color checks and corresponding integer bounds
have supporting Lean~4 proofs. The logarithmic limits above
are a paper argument. AI assisted in the research, drafting and
verification. OpenAI Codex assisted with this revision, including the
direct folding argument, the choice of parameters and checks of the
displayed tables. This preprint has not been externally peer reviewed.

\smallskip
\noindent{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\small\begin{thebibliography}{9}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\bibitem{chain}
C.~Bessiere, C.~Carbonnel and G.~Katsirelos.
Chain length and CSPs learnable with few queries.
In \emph{Proceedings of the AAAI Conference on Artificial Intelligence},
34 (2020), \href{https://doi.org/10.1609/aaai.v34i02.5499}{1420--1427}.
\bibitem{shrink}
J.~Brakensiek, V.~Guruswami, B.~M.~P. Jansen, V.~Lagerkvist and
M.~Wahlstr\"om.
Super-linear lower bounds for CSP non-redundancy via shrinking instances.
\href{https://arxiv.org/abs/2605.19055}{arXiv:2605.19055}, 2026.
\bibitem{upper}
J.~Brakensiek, D.~Conlon, V.~Guruswami, X.~He, J.~Nie, M.~Sankar
and H.-H.~H. Yu.
Upper bounds for CSP non-redundancy via locally decodable codes.
\href{https://arxiv.org/abs/2610.38664v1}{arXiv:2610.38664v1}, 2026.
\bibitem{notes}
a1gaoshanlaiyige.
BCK non-redundancy is not linear.
\emph{Mathematical Research Notes}, Release~01, manuscript~003,
December 2026.
\href{https://a1gaoshanlaiyige.github.io/math-research-notes/003/}{Reading edition}.
\end{thebibliography}
\end{document}